\documentclass[11pt]{article}
\usepackage[margin=.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{A two-axis margin bound for the pressure of 1324-avoiding binary matrices}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every fixed finite positive weight we give a strict
upper bound for the pressure of 1324-avoiding binary
matrices, improving the earlier product estimate in
terms of the 123-avoiding pressure. An injective
four-mark encoding reconstructs nonnegative integer
matrices from their row and column margins. A
necessary interval condition on each axis permits
an upper bound by a two-state transfer matrix in
a relaxed geometric product measure. The bound
applies to every positive rectangular size. At
unit weight it bounds the limiting side-length
root of the number of square avoiding matrices
by $(33+23\sqrt2+\sqrt{2079+1470\sqrt2})^2
<16902.2479$, compared with the previous product
bound $18463.9861\ldots$. This is an upper
bound, not an evaluation of the unknown true
growth constant. The paper proof is supported
by independent computational checks and partial
formal combinatorial proofs.
\end{abstract}

\section{Setting and statements}
Rows increase upwards and columns to the right.
A binary $m\times n$ matrix contains a permutation
$\pi$ of length $k$ if there are strictly increasing
row indices $i_1<\cdots<i_k$ and column indices
$j_1<\cdots<j_k$ such that the entries
$(i_a,j_{\pi(a)})$ are all ones. Other entries are
irrelevant: containment is non-induced.
Write $Z_\pi(m,n;w)$ for the sum of
$w^{|\operatorname{supp} M|}$ over all avoiding
binary matrices of that size, and put
\[
 p_\pi(w)=\lim_{n\to\infty}\frac1n\log Z_\pi(n,n;w).
\]
Logs are natural; the normalization is by the
side length, not by the number of cells.
Rastegar~\cite{rastegar} establishes pressure
existence in this setting by concatenation,
Fekete's lemma and exponential upper bounds.
For 1324 one can use block-antidiagonal
concatenation because the pattern is skew
indecomposable, and the finite estimate below
gives the exponential upper bound.

Proposition 5.4 of that version 1 preprint gives
$p_{1324}(w)\le2p_{123}(w)$, with strictness already
established for sufficiently small positive weights.
Section 7 requests sharper bounds; unit weight
is the specialization examined here, not a
verbatim separate question in the source.
Fix $0<w<\infty$ and set
\[
 x=\sqrt{\frac{w}{1+w}},\qquad q=1-x,\qquad H=1/q
 =1+w+\sqrt{w(1+w)}.
\]
Define
\[
 T=\begin{pmatrix}1-q^2x&q^3x\\1-q^2&q^3\end{pmatrix},
 \qquad F_s=(1,0)T^s(1,1)^\top\quad(s\ge0).
\]

\begin{theorem}\label{thm:main}
For all positive integers $m,n$,
\begin{equation}
 Z_{1324}(m,n;w)\le H^{4(m+n)}F_{m-1}F_{n-1}.
 \label{eq:rect}
\end{equation}
In particular, if $\lambda$ is the larger eigenvalue
of $T$, then
\begin{equation}
 p_{1324}(w)\le8\log H+2\log\lambda
 <8\log H=2p_{123}(w).
 \label{eq:pressure}
\end{equation}
The weaker frozen square inequality
\begin{equation}
 Z_{1324}(n,n;w)\le q^{-8n}
 (1-x^2q^6)^{\lfloor n/2\rfloor}
 \label{eq:frozen}
\end{equation}
also holds for every positive integer $n$.
\end{theorem}
The expression for $p_{123}$ used in
\eqref{eq:pressure} is Corollary 5.2 of
\cite{rastegar}. The finite rectangular estimate
is a strengthening of the frozen square target
and was formulated before the archived finite
computations.

\section{A colouring that handles ties}
The overlap colouring of Cibulka~\cite{cibulka}
and the four-letter approach of B\'ona~\cite{bona}
motivate our construction. The propagation rule
here is different from the strict southwest rule
in \cite{rastegar}: it deliberately uses weak
inequalities, including shared rows and columns.

Scan occupied cells of an avoiding support from
left to right by column and from bottom to
top within each column. A cell is coloured red
if it would complete a blue 132 occurrence,
or if an earlier red cell is weakly southwest
of it (both coordinates at most the new cell's
coordinates). Otherwise it is blue. When we
refer to strict southwest or northeast,
both coordinates must be strictly ordered.

The blue cells avoid 132, since the rightmost
cell of any such occurrence would trigger red.
No blue cell is weakly northeast of a red
cell: the latter would have occurred earlier
in the scan. Every red cell $u$ has a
red cell $z$ weakly southwest of it, possibly
$u$ itself, at which the blue-132 trigger
was used. To see this, follow earlier red
propagation predecessors until the scan position
cannot decrease further. For this $z$ there
are blue cells $a,b$ satisfying
\[
 c_a<c_b<c_z,\qquad r_a<r_z<r_b
\]
where $c,r$ denote column and row.

Suppose the red cells contain 213, with cells
$v,u,d$ in increasing column order and
$r_u<r_v<r_d$. Take blue witnesses $a,b$
and trigger $z$ for $u$. If $c_a<c_v$,
then $a,v,u,d$ form 1324, since
$r_a<r_z\le r_u$. Otherwise $c_b>c_v$,
even if $c_a=c_v$. If $r_b\ge r_v$,
weak propagation from red $v$ would have
forced the blue cell $b$ to be red. Therefore
$r_b<r_v<r_d$. Now $a,b,z,d$ form
1324: $c_z\le c_u<c_d$ and
$r_a<r_z<r_b<r_d$. Both contradictions
show that the red cells avoid 213.
Reading row ranks in column order is valid
because 132, 213 and 1324 are self-inverse.

Mark a blue cell $A$ when it has no
strictly southwest blue cell, and $B$ otherwise.
Mark a red cell $D$ when it has no
strictly northeast red cell, and $C$ otherwise.
By finite descent or ascent every $B$ has
a strictly southwest $A$ and every $C$ has
a strictly northeast $D$.

\section{Integer weights and reconstruction}
Replace each occupied cell by a positive
integer multiplicity. Its total geometric weight
is $\sum_{k\ge1}x^{2k}=w$. Consequently
$Z_{1324}$ equals the sum of $x^{2N}$
over all nonnegative integer matrices with
avoiding support and total mass $N$. The
colouring depends on the support alone.

\begin{lemma}\label{lem:injective}
The $4(m+n)$ integer margins recording the row
totals and column totals of the four marks
$A,B,C,D$ recover the marked matrix.
\end{lemma}
\begin{proof}
There cannot be two $A$ cells strictly increasing
in both coordinates. Process $A$ columns
from left to right, regarding the row totals as
supplies. Each column must take its prescribed
number of units from the highest remaining rows
first. Otherwise a lower row would be used
now and a strictly higher row later. Ties may
split the supplies of one row across columns.
This recovers all $A$ cells and multiplicities.

In column $j$, a row is eligible for $B$
if some $A$ lies strictly southwest of that
position. Every $B$ belongs to an eligible
row. Allocate the prescribed number of
$B$ units in this column from the lowest
remaining eligible rows first. Otherwise a
higher eligible row would receive units now
while a strictly lower eligible row retained
a unit for a later column. The earlier
$A$ witnessing eligibility of the lower row,
the higher current $B$ and the lower later
$B$ would constitute a blue 132. Thus the
allocation is forced even with repeated
rows or columns and multiplicity greater
than one. Existence of an allocation is
only required for margins actually arising from
an avoiding matrix.

Rotate by 180 degrees. Red 213-avoidance
becomes 132-avoidance, with $D,C$ respectively
in the roles of $A,B$. This recovers the
remaining colours and proves injectivity.
\end{proof}
Every unit appears twice among the margins,
so its factor $x^{2}$ can be regarded as
one factor $x$ per recorded margin unit.

\section{The two-axis interval obstruction}
For either axis write $A_j,B_j,C_j,D_j$ for
its four slot totals, in increasing order.
\begin{lemma}\label{lem:interval}
For $j<k$, $C_j>0$ and $B_k>0$ imply
\begin{equation}
 \sum_{i=j}^{k-1}(A_i+D_{i+1})>0.
 \label{eq:barrier}
\end{equation}
\end{lemma}
\begin{proof}
Choose a $C$ in slot $j$ and a $B$ in slot $k$.
The other coordinate of $C$ must strictly exceed
that of $B$, by weak red propagation.
Choose an $A$ strictly southwest of $B$
and a $D$ strictly northeast of $C$.
If \eqref{eq:barrier} fails, the $A$ must
lie strictly before slot $j$ on the chosen
axis, and the $D$ strictly after $k$. The
four cells in increasing chosen-axis order
are $A,C,B,D$, whose other coordinate ranks
are 1,3,2,4. This is 1324 on either axis
because the permutation is self-inverse,
a contradiction.
\end{proof}
The intervals include the endpoints $A_j$
and $D_k$. Forbidding all adjacent slots
containing a $C$ then a $B$ would be false:
for example the avoiding support
\[
 \begin{array}{cccc}
 .&B&.&D\\
 .&.&C&.\\
 A&.&.&B\\
 .&A&.&.
 \end{array}
\]
(displayed with the highest row at the top) has adjacent $C$ and $B$ in columns
3 and 4, protected by the $D$ endpoint in
column 4. Adjacent pure $C$-only and
$B$-only slots are still forbidden. This
illustrates why a literal transfer of
the permutation-word rule does not suffice.

\section{Exact summation of the relaxed constraints}
By Lemma~\ref{lem:injective} we may sum
the weights over a larger margin space,
dropping all restrictions except
\eqref{eq:barrier} on each axis.
In particular we no longer require that
the row and column totals of a mark agree.
The unrestricted normalizing factor is
$H^{4(m+n)}$, and under this relaxed sum
every margin coordinate has independent
geometric law $\Pr(K=k)=qx^k$,
$k\ge0$. This is a product law on
candidate records, not a claim of independence
of the actual margins of avoiding matrices.

For an axis of length $\ell$, group
the four coordinates
\[
 (A_i,D_{i+1},C_i,B_{i+1}),\qquad1\le i<\ell .
\]
The groups are disjoint, leaving the free
endpoint coordinates $A_\ell,C_\ell,D_1,B_1$.
Call gap $i$ a barrier when
$A_i+D_{i+1}>0$; absence of a barrier
has probability $q^2$. A run of gaps
without a barrier must not have a positive
$C$ flag followed by a positive $B$ flag,
including two positive flags in the same
gap. This is equivalent to \eqref{eq:barrier},
whose first and last inequality endpoints
are precisely those two flags.

Start in state 0. State 1 remembers a
positive $C$ flag since the last barrier.
A barrier resets to 0 irrespective of the
flags. Without a barrier, process $C$
before $B$, rejecting if the $B$ flag
is positive with $C$ remembered.
Put $h=q^2$. From 0, the probabilities
of moving to states 0 and 1 without
rejection are $1-h+hq$ and $hxq$.
From 1 they are $1-h$ and $hq$.
These are the entries of $T$. Thus
induction in the number of gaps shows
that survival has probability $F_{\ell-1}$,
including $F_0=1$. The axes are independent
under the enlarged margin law, so
Lemma~\ref{lem:interval} bounds the
total weight by
$H^{4(m+n)}F_{m-1}F_{n-1}$.
This proves \eqref{eq:rect}.

Even without considering successive gaps,
simultaneous positive $C$ and $B$ flags
in a gap without a barrier are rejected.
This has probability $q^2x^2$ independently
across disjoint gap groups. Consequently
$F_s\le(1-q^2x^2)^s$; for a square,
$q^2\ge q^6$ and
$2(n-1)\ge\lfloor n/2\rfloor$ give
\eqref{eq:frozen}, also when $n=1$.

\section{Spectral bound and unit weight}
The positive matrix $T$ has trace
$1-q^2+2q^3$ and determinant $q^4$.
The two eigenvalues are distinct and real
(the discriminant is the squared diagonal
difference plus four times the off-diagonal
product), and both are positive by their
sum and product. The larger is
\[
 \lambda=\frac{1-q^2+2q^3+
 \sqrt{(1-q^2+2q^3)^2-4q^4}}{2}.
\]
It is bounded by the maximum row sum
$1-q^2x^2<1$. Diagonalizing $T$
gives $F_s=O_w(\lambda^s)$, sufficient
in \eqref{eq:rect} on squares to prove
\eqref{eq:pressure}. This yields a
strict gap at every fixed finite positive
weight; no uniform gap as $w$ tends
to zero or infinity is asserted.

For $w=1$, $H=2+\sqrt2$. Then
$\mu=H^4\lambda$ is the larger root of
\[
 u^2-(66+46\sqrt2)u+(68+48\sqrt2)=0.
\]
The limiting growth constant for binary
matrices (the root is the $n$th root for
an $n\times n$ matrix) satisfies
\[
 \exp(p_{1324}(1))\le\mu^2
 =(33+23\sqrt2+\sqrt{2079+1470\sqrt2})^2.
\]
The rational test points
$13000864529/10^8$ and $13000864530/10^8$
are both above the vertex of the polynomial.
Evaluation has negative and positive signs,
respectively, by comparing squares of the rational
and radical terms. They give
$16902.2478<\mu^2<16902.2479$.
This brackets the \emph{bound}, not the
unknown growth constant itself. The prior
product bound is $(2+\sqrt2)^8
=18463.98613517\ldots$.

As a check at small positive weights,
$\lambda=1-(2-\sqrt3)x+O(x^2)$,
so the coefficient of $x$ in the pressure
upper bound is $4+2\sqrt3$. Using
Theorem 1.2 of \cite{rastegar} gives
B\'ona's earlier permutation estimate
$(2+\sqrt3)^2$~\cite{bona}, not a new
permutation growth record; stronger permutation
bounds are known.

\section{Computational and formal scope}
The frozen original package compared exact
support histograms from enumeration and inclusion-exclusion,
tested decoder uniqueness using a separate implementation
on up to 16 cells, and checked the flag-transfer
polynomials through five gaps. The independent
model-based review additionally enumerated supports
using forbidden masks generated from row and column
subsets, checking the colouring, both interval
conditions and exact reconstruction on every
avoiding input in the following finite tests.
\begin{table}[ht]
\centering
\caption{Independent finite enumerations. The ternary
test counts multiplicities, not binary supports.}
\begin{tabular}{lrrr}
\toprule
Rectangle & Alphabet & Inputs & Avoiders\\
\midrule
$4\times4$ & $0,1$ &65,536&61,440\\
$4\times5$ & $0,1$ &1,048,576&851,968\\
$5\times4$ & $0,1$ &1,048,576&851,968\\
$5\times5$ & $0,1$ &33,554,432&18,415,616\\
$4\times4$ & $0,1,2$ &43,046,721&34,543,665\\
\bottomrule
\end{tabular}
\end{table}
An independent exact row-sweep dynamic program
reconstructed the enumerators, with ternary
supports of size $k$ counted $2^k$ times.
For the 64 rectangles with sides in 1--8,
the reviewer also checked the finite polynomial
inequality for all positive weights by transforming
$y=x/(1-x)>0$, clearing positive denominators,
and checking nonnegative coefficients. For
squares up to 8 the same procedure checked
\eqref{eq:frozen}. At five gaps 745,216 of
1,048,576 flag words survived; their exact
counting polynomial matched the transfer method.
These are finite checks, not assumptions of
the all-size mathematical proof.

The original Lean 4.19.0 file \emph{Margins.lean}
proves combinatorial lemmas on bounded nonnegative
integer matrices: marked avoidance, injectivity,
the two-axis interval condition, flag acceptance
equivalence and the doubled weight count.
Its recursive colouring description is connected
to the scanned colouring on paper. A separate
reviewer's Lean 4.19.0 file \emph{Local.lean}
defines the scan recursively and verifies
scan existence, colour avoidance, integer-margin
uniqueness and positive interval witnesses;
the conversion of witnesses to sums is on paper.
The reported dependencies are subsets of
\emph{propext}, \emph{Classical.choice} and
\emph{Quot.sound}. Neither Lean check proves
the infinite geometric series summation, transfer
probabilities, spectral estimate, numeric bracket
or pressure result. Previous computations and
formal builds are described from the frozen
logs, not rerun during this manuscript preparation.

\section{Prior work and disclosure}
The overlap colouring, four letters and two-word
consecutive-factor obstruction have established
antecedents~\cite{cibulka,bona}; Ferrers reconstruction
and geometric weight changes are related to
Sections 5.2--5.3 of \cite{rastegar}. The
present argument requires handling tied matrix
positions and using both interval conditions
with integer multiplicities. It addresses
matrix pressure, not the exact 1324-avoiding
permutation growth limit or the exact matrix
growth constant. The extremal density and leading
large-weight term were already known. The
archived targeted literature screen was
incomplete, so priority is unresolved.

Original source code, exact finite evidence
and review logs are retained privately. The
original audit reports directly reading version 1
of the source paper; this manuscript uses its
frozen proof notes and independent audit, with a fresh targeted check of the source paper, Proposition 5.4 and Section 7. No comprehensive priority search is claimed.
I designed the AI orchestration, including the instructions and verification steps used throughout the research. AI assistance contributed to the mathematical
work, finite checks, model-based independent
review, and manuscript preparation. Independent human journal peer review has not occurred.

\end{document}